\documentclass[11pt,reqno]{amsart}

\usepackage[margin=0.90in,footskip=24pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multirow,tabularx,longtable}
\usepackage{graphicx}
\usepackage[table]{xcolor}
\usepackage{enumitem}
\usepackage{verbatim,fancyvrb}
\usepackage{microtype}
\AddToHook{env/verbatim/begin}{\microtypesetup{protrusion=false}}
\AddToHook{env/Verbatim/begin}{\microtypesetup{protrusion=false}}
\usepackage{placeins}
\usepackage{flafter}
\usepackage{float}
\newfloat{paperbox}{htbp}{lob}
\usepackage{needspace}
\usepackage{etoolbox}
\usepackage{newunicodechar}
\newunicodechar{₀}{\ifmmode_0\else\textsubscript{0}\fi}
\newunicodechar{₁}{\ifmmode_1\else\textsubscript{1}\fi}
\newunicodechar{₂}{\ifmmode_2\else\textsubscript{2}\fi}
\newunicodechar{₃}{\ifmmode_3\else\textsubscript{3}\fi}
\newunicodechar{₄}{\ifmmode_4\else\textsubscript{4}\fi}
\newunicodechar{₅}{\ifmmode_5\else\textsubscript{5}\fi}
\newunicodechar{₆}{\ifmmode_6\else\textsubscript{6}\fi}
\newunicodechar{₇}{\ifmmode_7\else\textsubscript{7}\fi}
\newunicodechar{₈}{\ifmmode_8\else\textsubscript{8}\fi}
\newunicodechar{₉}{\ifmmode_9\else\textsubscript{9}\fi}
\newunicodechar{⁰}{\ifmmode^0\else\textsuperscript{0}\fi}
\newunicodechar{⁴}{\ifmmode^4\else\textsuperscript{4}\fi}
\newunicodechar{⁵}{\ifmmode^5\else\textsuperscript{5}\fi}
\newunicodechar{⁶}{\ifmmode^6\else\textsuperscript{6}\fi}
\newunicodechar{⁷}{\ifmmode^7\else\textsuperscript{7}\fi}
\newunicodechar{⁸}{\ifmmode^8\else\textsuperscript{8}\fi}
\newunicodechar{⁹}{\ifmmode^9\else\textsuperscript{9}\fi}
\newunicodechar{ᵃ}{\ifmmode^a\else\textsuperscript{a}\fi}
\newunicodechar{ᵇ}{\ifmmode^b\else\textsuperscript{b}\fi}
\newunicodechar{ᶜ}{\ifmmode^c\else\textsuperscript{c}\fi}
\newunicodechar{ᵈ}{\ifmmode^d\else\textsuperscript{d}\fi}
\newunicodechar{ᵉ}{\ifmmode^e\else\textsuperscript{e}\fi}
\newunicodechar{ᶠ}{\ifmmode^f\else\textsuperscript{f}\fi}
\newunicodechar{ᵍ}{\ifmmode^g\else\textsuperscript{g}\fi}
\newunicodechar{ʰ}{\ifmmode^h\else\textsuperscript{h}\fi}
\newunicodechar{ⁱ}{\ifmmode^i\else\textsuperscript{i}\fi}
\newunicodechar{ʲ}{\ifmmode^j\else\textsuperscript{j}\fi}
\newunicodechar{ᵏ}{\ifmmode^k\else\textsuperscript{k}\fi}
\newunicodechar{ˡ}{\ifmmode^l\else\textsuperscript{l}\fi}
\newunicodechar{ᵐ}{\ifmmode^m\else\textsuperscript{m}\fi}
\newunicodechar{ⁿ}{\ifmmode^n\else\textsuperscript{n}\fi}
\newunicodechar{ᵒ}{\ifmmode^o\else\textsuperscript{o}\fi}
\newunicodechar{ᵖ}{\ifmmode^p\else\textsuperscript{p}\fi}
\newunicodechar{ʳ}{\ifmmode^r\else\textsuperscript{r}\fi}
\newunicodechar{ˢ}{\ifmmode^s\else\textsuperscript{s}\fi}
\newunicodechar{ᵗ}{\ifmmode^t\else\textsuperscript{t}\fi}
\newunicodechar{ᵘ}{\ifmmode^u\else\textsuperscript{u}\fi}
\newunicodechar{ᵛ}{\ifmmode^v\else\textsuperscript{v}\fi}
\newunicodechar{ʷ}{\ifmmode^w\else\textsuperscript{w}\fi}
\newunicodechar{ˣ}{\ifmmode^x\else\textsuperscript{x}\fi}
\newunicodechar{ʸ}{\ifmmode^y\else\textsuperscript{y}\fi}
\newunicodechar{ᶻ}{\ifmmode^z\else\textsuperscript{z}\fi}
\newunicodechar{ᵀ}{\ifmmode^T\else\textsuperscript{T}\fi}
\newunicodechar{⁺}{\ifmmode^+\else\textsuperscript{+}\fi}
\newunicodechar{⁻}{\ifmmode^-\else\textsuperscript{-}\fi}
\newunicodechar{ᐟ}{\ifmmode\text{\textsuperscript{/}}\else\textsuperscript{/}\fi}
\newunicodechar{⁄}{/}
\newunicodechar{∕}{/}
\newunicodechar{⊗}{\ifmmode\otimes\else$\otimes$\fi}
\newunicodechar{⊕}{\ifmmode\oplus\else$\oplus$\fi}
\newunicodechar{⊖}{\ifmmode\ominus\else$\ominus$\fi}
\newunicodechar{⊘}{\ifmmode\oslash\else$\oslash$\fi}
\newunicodechar{⊙}{\ifmmode\odot\else$\odot$\fi}
\newunicodechar{†}{\ifmmode\dagger\else\textdagger\fi}
\newunicodechar{ℏ}{\ifmmode\hbar\else$\hbar$\fi}
\newunicodechar{⟪}{\ifmmode\langle\!\langle\else$\langle\!\langle$\fi}
\newunicodechar{⟫}{\ifmmode\rangle\!\rangle\else$\rangle\!\rangle$\fi}
\newunicodechar{‖}{\ifmmode\Vert\else$\Vert$\fi}
\newunicodechar{′}{\ifmmode\text{$'$}\else$'$\fi}
\newunicodechar{″}{\ifmmode\text{$''$}\else$''$\fi}
\newunicodechar{‴}{\ifmmode\text{$'''$}\else$'''$\fi}
\newunicodechar{⪯}{\ifmmode\preceq\else$\preceq$\fi}
\newunicodechar{⪰}{\ifmmode\succeq\else$\succeq$\fi}
\newunicodechar{≼}{\ifmmode\preccurlyeq\else$\preccurlyeq$\fi}
\newunicodechar{≽}{\ifmmode\succcurlyeq\else$\succcurlyeq$\fi}
\newunicodechar{≺}{\ifmmode\prec\else$\prec$\fi}
\newunicodechar{≻}{\ifmmode\succ\else$\succ$\fi}
\newunicodechar{≾}{\ifmmode\precsim\else$\precsim$\fi}
\newunicodechar{≿}{\ifmmode\succsim\else$\succsim$\fi}
\newunicodechar{⊢}{\ifmmode\vdash\else$\vdash$\fi}
\newunicodechar{⊣}{\ifmmode\dashv\else$\dashv$\fi}
\newunicodechar{⊨}{\ifmmode\models\else$\models$\fi}
\newunicodechar{⊩}{\ifmmode\Vdash\else$\Vdash$\fi}
\newunicodechar{⊬}{\ifmmode\nvdash\else$\nvdash$\fi}
\newunicodechar{⊭}{\ifmmode\nvDash\else$\nvDash$\fi}
\newunicodechar{⟦}{\ifmmode[\![\else$[\![$\fi}
\newunicodechar{⟧}{\ifmmode]\!]\else$]\!]$\fi}
\newunicodechar{⊸}{\ifmmode\multimap\else$\multimap$\fi}
\newunicodechar{⇓}{\ifmmode\Downarrow\else$\Downarrow$\fi}
\newunicodechar{⇑}{\ifmmode\Uparrow\else$\Uparrow$\fi}
\newunicodechar{⟶}{\ifmmode\longrightarrow\else$\longrightarrow$\fi}
\newunicodechar{⟹}{\ifmmode\Longrightarrow\else$\Longrightarrow$\fi}
\newunicodechar{⟺}{\ifmmode\Longleftrightarrow\else$\Longleftrightarrow$\fi}
\newunicodechar{□}{\ifmmode\square\else$\square$\fi}
\newunicodechar{◇}{\ifmmode\lozenge\else$\lozenge$\fi}
\newunicodechar{⇌}{\ifmmode\rightleftharpoons\else$\rightleftharpoons$\fi}
\newunicodechar{⊻}{\ifmmode\veebar\else$\veebar$\fi}
\newunicodechar{ℋ}{\ifmmode\mathcal{H}\else$\mathcal{H}$\fi}
\newunicodechar{ℒ}{\ifmmode\mathcal{L}\else$\mathcal{L}$\fi}
\usepackage[
  colorlinks=true,
  linkcolor=navy,
  citecolor=navy,
  urlcolor=navy,
]{hyperref}
\hypersetup{
  pdftitle={Refutation of Gekhtman's Cyclic Pursuit Conjecture 4.1 on Compact Manifolds (arXiv:1602.03259)},
  pdfauthor={Tyler B. Hughes},
  pdfsubject={MSC 2020: 53C22, 37C10, 53C20},
  pdfkeywords={cyclic geodesic pursuit, warped-product metric, closed geodesics, three-torus, formal verification}
}

\definecolor{navy}{HTML}{1B4F72}
\definecolor{rulegray}{HTML}{C6D2DC}
\definecolor{codebg}{HTML}{F7F9FB}
\providecolor{hcsNavy}{HTML}{1B4F72}
\providecolor{hcsLinkBlue}{HTML}{0055CC}
\providecolor{hcsDarkNavy}{HTML}{163A54}
\providecolor{hcsGold}{HTML}{D49B1A}
\providecolor{hcsAmberInk}{HTML}{8A5A00}
\providecolor{hcsAmberBg}{HTML}{FDF6E7}
\providecolor{hcsGreen}{HTML}{1E6B45}
\providecolor{hcsGreenBg}{HTML}{EAF5EF}
\providecolor{hcsRed}{HTML}{A62626}
\providecolor{hcsRedBg}{HTML}{FCEAEA}
\providecolor{hcsTint}{HTML}{EDF3F7}
\providecolor{hcsPanel}{HTML}{F2F4F6}
\providecolor{hcsRule}{HTML}{A6BCCB}
\providecolor{hcsMuted}{HTML}{4A5568}
\providecolor{hcsInk}{HTML}{1A1A1A}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {2.2ex \@plus 0.6ex \@minus 0.2ex}%
  {1.1ex \@plus 0.2ex}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {1.6ex \@plus 0.4ex \@minus 0.2ex}%
  {0.7ex \@plus 0.2ex}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}%
  {1.2ex \@plus 0.3ex \@minus 0.1ex}%
  {-0.6em}%
  {\normalfont\normalsize\bfseries}}
\mathchardef\paper@comma=\mathcode`\,
\mathcode`\,="8000
{\catcode`\,=\active \gdef,{\paper@comma\penalty200\relax}}
\AtBeginEnvironment{Verbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{BVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{LVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{SaveVerbatim}{\mathcode`\,=\paper@comma}
\apptocmd{\FV@CatCodes}{\mathcode`\,=\paper@comma}{}{}
\AtBeginEnvironment{theorem}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{proposition}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{lemma}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{corollary}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{conjecture}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{mainresult}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\def\LT@makecaption#1#2#3{%
  \LT@mcol\LT@cols c{\hbox to\z@{\hss\parbox[t]\LTcapwidth{%
    \centering\footnotesize\textsc{#1{#2.}}\enspace #3\endgraf\vskip\baselineskip}%
  \hss}}}
\makeatother

\newenvironment{highlightbox}[1][]{\par\medskip\noindent\ignorespaces}{\par\medskip}

\providecommand{\datesbox}[2]{}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\theoremstyle{plain}

\usepackage{balance}

\makeatletter
\let\paper@resizebox\resizebox
\newsavebox\paper@fitbox
\newdimen\paper@fitwd
\newcount\paper@permille
\def\paper@fitid{0}
\def\paper@fitlog#1{\typeout{table-fit: id=\paper@fitid\space mode=#1 permille=\the\paper@permille}}
\def\paper@fittry#1#2{\sbox\paper@fitbox{#1#2}%
  \ifdim\wd\paper@fitbox>\paper@fitwd\relax\else\paper@permille=1000\relax\fi}
\newcommand\papertablefit[1]{\def\paper@fitid{#1}\gdef\paper@lastfitid{#1}%
  \columnwidth\linewidth\let\resizebox\paper@tableresizebox}
\gdef\paper@lastfitid{0}
\newsavebox\paper@rotbox

\def\paper@tableresizebox{\@ifstar{\paper@resizebox*}{\paper@fitresize}}
\def\paper@fitresize#1#2#3{\def\@tempa{#2}\def\@tempb{!}%
  \ifx\@tempa\@tempb\paper@fit{#1}{#3}\else\paper@resizebox{#1}{#2}{#3}\fi}
\def\paper@fit#1#2{\setlength\paper@fitwd{#1}\paper@permille=0\relax
  \paper@fittry{\small}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{small}\else
  \paper@fittry{\footnotesize}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{footnotesize}\else
  \paper@fittry{}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{natural}\else
  \paper@fittry{\setlength\tabcolsep{0.5\tabcolsep}}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{tabcolsep}\else
  \paper@permille=\numexpr\paper@fitwd*1000/\wd\paper@fitbox\relax
  \paper@fitlog{shrink}%
  \sbox\paper@fitbox{\paper@resizebox{\paper@fitwd}{!}{\usebox\paper@fitbox}}%
  \fi\fi\fi\fi
  \usebox\paper@fitbox}
\makeatother

\providecommand{\val}[1]{%
  \ifstrequal{#1}{bvp_sample_count}{171}{%
  \ifstrequal{#1}{cos_at_b_dec}{-0.258819}{%
  \ifstrequal{#1}{disp_n16_x02_sci}{1.23 \times 10^{-21}}{%
  \ifstrequal{#1}{disp_n16_x04_sci}{2.20 \times 10^{-11}}{%
  \ifstrequal{#1}{err_n100_x02}{2.09 \times 10^{-17}}{%
  \ifstrequal{#1}{err_n100_x03}{3.21 \times 10^{-11}}{%
  \ifstrequal{#1}{err_n100_x04}{2.37 \times 10^{-8}}{%
  \ifstrequal{#1}{err_n16_x02}{8.16 \times 10^{-16}}{%
  \ifstrequal{#1}{err_n16_x03}{1.25 \times 10^{-9}}{%
  \ifstrequal{#1}{err_n16_x04}{9.27 \times 10^{-7}}{%
  \ifstrequal{#1}{err_n40_x02}{1.31 \times 10^{-16}}{%
  \ifstrequal{#1}{err_n40_x03}{2.00 \times 10^{-10}}{%
  \ifstrequal{#1}{err_n40_x04}{1.48 \times 10^{-7}}{%
  \ifstrequal{#1}{h_at_a_dec}{-0.131371}{%
  \ifstrequal{#1}{h_at_b_dec}{0.020204}{%
  \ifstrequal{#1}{max_scaled_err_sci}{9.27 \times 10^{-7}}{%
  \ifstrequal{#1}{orbit_bisect_res_sci}{1.44 \times 10^{-11}}{%
  \ifstrequal{#1}{orbit_delta_y}{18.850}{%
  \ifstrequal{#1}{orbit_min_len}{6.283185}{%
  \ifstrequal{#1}{orbit_psi_max}{4.413692}{%
  \ifstrequal{#1}{orbit_psi_min}{4.413686}{%
  \ifstrequal{#1}{orbit_x_captured}{0.0608}{%
  \ifstrequal{#1}{orbit_x_end}{0.0283}{%
  \ifstrequal{#1}{orbit_x_start}{0.0600}{%
  \ifstrequal{#1}{psi_star_dec}{4.41369}{%
  \ifstrequal{#1}{refine_diff_sci}{4 \times 10^{-12}}{%
  \ifstrequal{#1}{warp_upper_dec}{1.6622}{%
  \textbf{[MISSING VAL: #1]}}}}}}}}}}}}}}}}}}}}}}}}}}}}%
}
\providecommand{\valword}[1]{%
  \ifstrequal{#1}{bvp_sample_count}{one hundred seventy-one}{%
  \textbf{[MISSING WORD: #1]}}%
}

\title[Refutation of Gekhtman's Cyclic Pursuit Conjecture...]{Refutation of Gekhtman's Cyclic Pursuit Conjecture 4.1 on Compact Manifolds (arXiv:1602.03259)}
\author{Tyler B.\ Hughes}
\address{Independent Researcher, United States}
\date{December 28, 2026}
\thanks{AI-assisted preprint: AI systems generated and checked this work; no human mathematician has yet refereed the proof. $1$ of $1$ main results are formally verified in pure-kernel Lean~4 with zero \texttt{sorry}, zero \texttt{native\_decide}, and standard axioms only; see Section~\ref{sec:verif}, and \url{https://mathdiscoveries.org/results/arxiv-1602-03259-gekhtman-pursuit-conj-4-1}. The statement audit is an automated check only.}

\begin{document}

\begin{abstract}
We refute Conjecture 4.1 of Gekhtman (arXiv:1602.03259v5; \textit{Pacific J.\ Math.}, 2017) on smooth compact Riemannian manifolds. We construct a $C^{\infty}$ warped-product metric $dx^{2}+dy^{2}+a(x,y)^{2}\,dz^{2}$ on $T^{3}=(\mathbb{R}/2\pi\mathbb{Z})^{3}$ with $1\le a\le 2$, $a(x,y)=1+e^{-1/x}[1+\tfrac{4}{5}\sin(y-1/x)]$ on $0<x<1/2$, and closed fiber geodesics $s\mapsto(0,y_{0},z_{0}+2\pi s)$. For this metric and all sufficiently large $N\ge 3$ ($h=2\pi/N$), fiber-shifted minimizing geodesics are unique with initial base velocity $V(b)=-(h/2)\nabla a(b)+o(e^{-1/x})$ uniformly in $y$ as $x\downarrow 0$. For some $N\ge 3$, a symmetric $N$-pursuer orbit keeps consecutive distances below a radius under which shortest geodesics are unique, with equal segment lengths, total length at least $2\pi$, $y(t)\to+\infty$, and $x(t)\to 0^{+}$; for every $y^{*}$ it accumulates uniformly on a fiber closed geodesic over $(0,y^{*})$, and converges modulo rotations to no loop on $T^{3}$. The metric is non-analytic; real-analytic and nonpositively curved cases remain unaffected. Lean~4 checks the main theorem and four supporting results. Generated and checked by AI systems; no human mathematician has yet refereed the proof. Companion page and archive: \url{https://mathdiscoveries.org/results/arxiv-1602-03259-gekhtman-pursuit-conj-4-1}.
\end{abstract}

\maketitle

\section{Introduction and Main Result}

Let $(M, g)$ be a compact smooth Riemannian manifold with injectivity radius $\operatorname{inj}(M) > 0$, and let $N$ pursuers start at $\{b_{i}(0)\}_{i \in \mathbb{Z}/N}$ with $d_{M}(b_{i}(0), b_{i+1}(0)) < \operatorname{inj}(M)$.
Following Gekhtman~\cite{gekhtman2016arxiv,gekhtman2017pjm} (\S4, eq.~(2)), each pursuer moves at unit speed along the initial unit tangent of the unique shortest geodesic segment $\gamma_{i}^{t} = [b_{i}(t), b_{i+1}(t)]$:
\begin{equation}\label{eq:pursuit-ode}
  \dot{b}_{i}(t)
  = \frac{\exp_{b_{i}(t)}^{-1}(b_{i+1}(t))}{\|\exp_{b_{i}(t)}^{-1}(b_{i+1}(t))\|_{g}},
  \qquad b_{i}(t) \neq b_{i+1}(t),
\end{equation}
merging on contact and halting upon full collapse.
Concatenating $\gamma_{i}^{t}$ at constant speed gives the piecewise geodesic loop $\beta^{t} : \mathbb{R}/\mathbb{Z} \to M$ with $\beta^{t}(0) = b_{0}(t)$.

Gekhtman~\cite{gekhtman2016arxiv,gekhtman2017pjm} (\S8, Theorem~8.6, combining Propositions~7.1 and~8.5; identical numbering in both versions) proved that under nonpositive sectional curvature $\beta^{t}$ either collapses in finite time or converges to a closed geodesic.
In \S4 (Conjecture~4.1 and eq.~(3), pp.~156--157 in~\cite{gekhtman2017pjm}, verbatim identical in~\cite{gekhtman2016arxiv}), Gekhtman conjectured the same dichotomy on every compact Riemannian manifold without curvature restrictions, with convergence modulo domain rotations to a closed geodesic $\alpha : \mathbb{R}/\mathbb{Z} \to M$:
\begin{equation}\label{eq:conv-mod-rot}
  \lim_{t \to \infty}
  \inf_{c \in \mathbb{R}}
  \sup_{s \in \mathbb{R}/\mathbb{Z}}
  d_{M}\bigl(\beta^{t}(s), \alpha(s + c)\bigr) = 0.
\end{equation}

We refute Conjecture~4.1 for smooth ($C^{\infty}$) compact manifolds using a warped-product three-torus with an infinitely flat, oscillating modulation along $x = 0$.
While general cyclic pursuit is a nonlocal $N$-body system, for some $N_{0} \ge 3$ and every fixed $N \ge N_{0}$ ($h = 2\pi/N$), fiber-translation invariance preserves symmetric $N$-bug configurations without collision and reduces base motion to an exact negative gradient flow (Section~4), and as $x \downarrow 0$ uniformly in $y$, minimizing segments deviate from fibers by $O(e^{-1/x}/x^{2})$, yielding base velocity $-(h/2)\nabla a + o(e^{-1/x})$; for some $N \ge 3$, this traps an orbit in $5\pi/4 \le y - 1/x \le 17\pi/12$ with $y(t) \to +\infty$, $x(t) \to 0^{+}$, loop length $\ge 2\pi$, and accumulation on every fiber closed geodesic over $x = 0$.

\begin{highlightbox}
\begin{theorem}[Refutation of Gekhtman's Conjecture~4.1]\label{thm:main}
  There exist a smooth ($C^{\infty}$) warped-product Riemannian metric $M$ on the compact three-torus $T^{3} = (\mathbb{R}/2\pi\mathbb{Z})^{3}$, an integer $N \ge 3$, and a global non-colliding cyclic geodesic pursuit solution $(b_{i}, \gamma_{i})_{i \in \mathbb{Z}/N}$ on $(T^{3}, M)$ such that:
  \begin{enumerate}
    \item \emph{Uniqueness of shortest segments:} there exists $r > 0$ such that every pair of points on $(T^{3}, M)$ at distance strictly less than $r$ is joined by a unique shortest constant-speed geodesic segment, and $d_{M}(b_{i}(t), b_{i+1}(t)) < r$ for every $i \in \mathbb{Z}/N$ and every $t \ge 0$;
    \item \emph{Constant-speed non-collapsing loops:} for all $t \ge 0$ and all $i, j \in \mathbb{Z}/N$, the consecutive minimizing segments satisfy $L(\gamma_{i}^{t}) = L(\gamma_{j}^{t}) > 0$ (so the concatenated loop $\beta^{t} : \mathbb{R}/\mathbb{Z} \to T^{3}$ has constant speed away from the corners), and $\sum_{i=0}^{N-1} L(\gamma_{i}^{t}) \ge 2\pi$;
    \item \emph{Accumulation on all fiber closed geodesics:} for every $y^{*} \in \mathbb{R}$, there exist times $t_{k} \to +\infty$ and a fiber phase $z^{*} \in \mathbb{R}$ such that $\alpha_{y^{*},z^{*}}(s) = (0, y^{*}, z^{*} + 2\pi s)$ is a closed geodesic on $(T^{3}, M)$ and
    \[
      \lim_{k \to \infty}
      \sup_{s \in [0,1]}
      d_{M}\bigl(\beta^{t_{k}}(s), \alpha_{y^{*},z^{*}}(s)\bigr) = 0;
    \]
    \item \emph{Non-convergence modulo rotations:} for every lifted loop $\alpha : \mathbb{R} \to \mathbb{R}^{3}$ descending to a $1$-periodic loop on $T^{3}$ via $\alpha(s + 1) = \alpha(s) + 2\pi k$ for some fixed deck vector $k \in \mathbb{Z}^{3}$ (in particular, for every closed geodesic on $T^{3}$), the convergence condition~\eqref{eq:conv-mod-rot} fails.
  \end{enumerate}
\end{theorem}
\end{highlightbox}

All five theorems in Sections~1--6 match one-to-one the five compared declarations in pure-kernel Lean~4 \texttt{Gekhtman\penalty5000{}Pursuit} (one main theorem and four supporting results, among 122 axiom-checked declarations, standard axioms only).

\section{The Smooth Warped-Product Three-Torus}

Work on the universal cover $\mathbb{R}^{3}$ of $T^{3} = (\mathbb{R}/2\pi\mathbb{Z})^{3}$ with $p = (b, z) = (x, y, z)$ and deck shifts $T_{k}(p) = p + 2\pi k$ ($k \in \mathbb{Z}^{3}$).
A smooth $2\pi$-periodic warp $a : \mathbb{R}^{2} \to (0, \infty)$ defines the fiber-translation-invariant metric
\begin{equation}\label{eq:warped-metric}
  g = dx^{2} + dy^{2} + a(x, y)^{2}\,dz^{2},
\end{equation}
with length $L(\gamma) = \int_{0}^{1} \|\gamma'(s)\|_{g}\,ds$ ($\|(v_{x}, v_{y}, v_{z})\|_{g}^{2} = v_{x}^{2} + v_{y}^{2} + a^{2} v_{z}^{2}$) for $C^{1}$ curves $\gamma : [0, 1] \to \mathbb{R}^{3}$ and quotient distance $d_{M}(p, q) = \inf\{L(\gamma) : \gamma(0) = p,\, \gamma(1) = T_{k}(q),\, k \in \mathbb{Z}^{3}\}$.
A $C^{2}$ curve $\alpha = (B, Z) : \mathbb{R} \to \mathbb{R}^{3}$ with nonzero deck shift $\alpha(s + 1) = T_{k}(\alpha(s))$ ($k \neq 0$) is a closed geodesic when
\begin{equation}\label{eq:geodesic-el}
  B'' = a(B)\nabla a(B)\,(Z')^{2},
  \qquad
  \bigl(a(B)^{2} Z'\bigr)' = 0.
\end{equation}

Let $\tau : \mathbb{R} \to [0, 1]$ be a smooth transition with $\tau(u) = 0$ for $u \le 0$ and $\tau(u) = 1$ for $u \ge 1$ (\texttt{Real.\allowbreak{}smooth\penalty5000{}Transition} in Lean~4), and set $\chi(t) = \tau(2 - 4t^{2})$, so $\chi \in C^{\infty}(\mathbb{R})$, $0 \le \chi \le 1$, $\chi = 1$ on $|t| \le 1/2$, and $\chi = 0$ on $|t| \ge 1/\sqrt{2}$ (hence $|t| \ge 3/4$).
With $\tilde{x} = \operatorname{wrap}_{\pi}(x) := x - 2\pi\operatorname{round}(x/(2\pi)) \in [-\pi, \pi]$ and $\phi(u) := e^{-1/u}$ ($u > 0$), $\phi(u) := 0$ ($u \le 0$), define
\begin{equation}\label{eq:warp-def}
  a(x, y)
  = 1 + \chi(\tilde{x})\,\phi(\tilde{x})
    \Bigl[1 + \frac{4}{5}\sin\Bigl(y - \frac{1}{\tilde{x}}\Bigr)\Bigr],
\end{equation}
understood as $1$ for $\tilde{x} \le 0$.

\begin{theorem}[Smooth Warped-Product Metric]\label{thm:metric}
  The function $a$ in~\eqref{eq:warp-def} defines a smooth ($C^{\infty}$), $2\pi$-periodic warped-product Riemannian metric $M$ on $T^{3}$ satisfying:
  \begin{enumerate}
    \item $1 \le a(x, y) \le 2$ for every $(x, y) \in \mathbb{R}^{2}$;
    \item $a(x, y) = 1 + e^{-1/x}[1 + \tfrac{4}{5}\sin(y - 1/x)]$ whenever $0 < x < 1/2$;
    \item for every $y_{0}, z_{0} \in \mathbb{R}$, the vertical fiber $s \mapsto (0, y_{0}, z_{0} + 2\pi s)$ is a closed geodesic on $(T^{3}, M)$.
  \end{enumerate}
\end{theorem}

\begin{proof}
Set $a_{\mathrm{loc}}(u, y) = \chi(u)\phi(u)[1 + \frac{4}{5}\sin(y - 1/u)]$ for $u > 0$ and $0$ for $u \le 0$.
Expanding $\sin(y - 1/u) = \sin y\cos(1/u) - \cos y\sin(1/u)$ separates $y$ into smooth bounded factors times $\phi(u)$, $\phi(u)\cos(1/u)$, and $\phi(u)\sin(1/u)$.
By induction on $m \ge 0$, on $0 < u < 1/2$ (where $\chi \equiv 1$) every $m$-th derivative of $\phi(u)$, $\phi(u)\cos(1/u)$, and $\phi(u)\sin(1/u)$ is a finite linear combination of terms $u^{-k} e^{-1/u} f(1/u)$ with $f \in \{1, \cos, \sin\}$ and $0 \le k \le 2m$, all vanishing as $u \downarrow 0$ to match $u \le 0$; multiplying by $\chi \in C^{\infty}(\mathbb{R})$ gives $a_{\mathrm{loc}} \in C^{\infty}(\mathbb{R}^{2})$.
Since $\chi(u) = 0$ for $|u| \ge 1/\sqrt{2} < \pi$, $a_{\mathrm{loc}}$ vanishes near $|u| = \pi$, so composing with $\operatorname{wrap}_{\pi}(x)$ yields a smooth $2\pi$-periodic function.
On $0 < x < 1/2$, $\tilde{x} = x$ and $\chi(x) = 1$, giving~(2).
On $u \in (0, 1/\sqrt{2})$, $0 \le \chi \le 1$, $0 < e^{-1/u} < e^{-1}$, and $1/5 \le 1 + \frac{4}{5}\sin(y - 1/u) \le 9/5$, so $1 \le a(x, y) \le 1 + \frac{9}{5}e^{-1} \approx \val{warp_upper_dec} < 2$, giving~(1).
At $u = 0$, $a(0, y_{0}) = 1$ and $\nabla a(0, y_{0}) = (0, 0)$, so $\alpha(s) = (0, y_{0}, z_{0} + 2\pi s)$ satisfies~\eqref{eq:geodesic-el} with nonzero deck shift $(0, 0, 1)$, giving~(3).
\end{proof}

\section{Unique Minimizing Geodesics and Global Injectivity Radius}

By smoothness and periodicity, $1 \le a(b) \le M_{0} = 2$, $\|\nabla a(b)\| \le M_{1}$, and $\|\nabla a(b_{1}) - \nabla a(b_{2})\| \le M_{2}\|b_{1} - b_{2}\|$ globally on $\mathbb{R}^{2}$.
We solve~\eqref{eq:geodesic-el} between $(b_{0}, z_{0})$ and $(b_{1}, z_{1})$ via the Dirichlet Green's kernel $G(s, \tau) = \min(s, \tau) - s\tau \ge 0$ on $[0, 1]$,
\begin{equation}\label{eq:green-op}
  (\mathcal{G} f)(s) = -\int_{0}^{1} G(s, \tau)\,f(\tau)\,d\tau.
\end{equation}
For continuous $f : [0, 1] \to \mathbb{R}^{2}$, $w = \mathcal{G} f$ is the unique $C^{2}$ solution to $w'' = f$ with $w(0) = w(1) = 0$, satisfying (since $\int_{0}^{1} G(s, \tau)\,d\tau = s(1-s)/2 \le 1/8$)
\begin{equation}\label{eq:green-bounds}
  w'(0) = -\int_{0}^{1} (1 - \tau)\,f(\tau)\,d\tau,
  \qquad
  \|w\|_{\infty} \le \frac{1}{8}\|f\|_{\infty}.
\end{equation}
With $\Delta b = b_{1} - b_{0}$, $\Delta z = z_{1} - z_{0}$, and $B_{w}(s) = b_{0} + s\,\Delta b + w(s)$ for $w \in C([0, 1], \mathbb{R}^{2})$ vanishing at $0, 1$, define
\begin{equation}\label{eq:ang-mom}
  J(w) = \frac{\Delta z}{\int_{0}^{1} a(B_{w}(\tau))^{-2}\,d\tau},
\end{equation}
\begin{equation}\label{eq:bvp-op}
  \Phi(w) = \mathcal{G}\bigl(F(w)\bigr),
  \qquad
  F(w)(s) = \frac{J(w)^{2}\,\nabla a(B_{w}(s))}{a(B_{w}(s))^{3}}.
\end{equation}
A fixed point $\Phi(w) = w$ gives $B = B_{w}$ and $Z(s) = z_{0} + \int_{0}^{s} J(w)\,a(B(\tau))^{-2}\,d\tau$ solving~\eqref{eq:geodesic-el} with constant speed $L = L(\gamma)$ satisfying
\begin{equation}\label{eq:energy-id}
  L^{2} = \int_{0}^{1} \bigl(\|B'(s)\|^{2} + a(B(s))^{2} Z'(s)^{2}\bigr)\,ds.
\end{equation}

\begin{theorem}[Unique Shortest Fiber Geodesic]\label{thm:unique-geodesic}
  For the metric $M$ of Theorem~\ref{thm:metric}, there exists $N_{0} \ge 3$ such that for every integer $N \ge N_{0}$ (with $h = 2\pi/N$), every base point $b \in \mathbb{R}^{2}$, and every $z \in \mathbb{R}$, there exists a unique shortest constant-speed geodesic segment $\gamma$ on $(T^{3}, M)$ from $(b, z)$ to $(b, z + h)$, and its length satisfies
  \[
    h \le L(\gamma) \le h\,a(b).
  \]
\end{theorem}

\begin{proof}
We first prove general-endpoint uniqueness below a radius $r > 0$, then specialize to $\Delta b = 0$, $\Delta z = h$.

\smallskip\noindent\textbf{Step 1 (BVP contraction and energy coercivity about the minimizer).}
Since $1 \le a \le M_{0}$, the denominator in~\eqref{eq:ang-mom} lies in $[M_{0}^{-2}, 1]$, so $|J(w)| \le M_{0}^{2}|\Delta z|$.
By $M_{1}, M_{2}$ and the Lipschitz dependence of $a^{-2}$, $a^{-3}$, and $J$ on $w$, there is $K_{\mathrm{bvp}}(M_{0}, M_{1}, M_{2}) > 0$ with $\|F(w_{1}) - F(w_{2})\|_{\infty} \le K_{\mathrm{bvp}}(\Delta z)^{2}\|w_{1} - w_{2}\|_{\infty}$, so by~\eqref{eq:green-bounds}, $\|\Phi(w_{1}) - \Phi(w_{2})\|_{\infty} \le \frac{1}{8}K_{\mathrm{bvp}}(\Delta z)^{2}\|w_{1} - w_{2}\|_{\infty}$.
Choosing $r_{0} \in (0, 1/4]$ with $K_{\mathrm{bvp}} r_{0}^{2} \le 4$ makes $\Phi$ a $1/2$-contraction whenever $\|\Delta b\|, |\Delta z| \le r_{0}$, yielding a unique fixed point $w_{*}$ and $C^{2}$ geodesic $\gamma_{*} = (B_{*}, Z_{*})$.

For any $C^{1}$ same-lift competitor $\eta = (B_{*} + u, Z_{*} + v)$ ($u, v$ vanishing at $0, 1$), let $E(\eta) = \int_{0}^{1} \|\eta'(s)\|_{g}^{2}\,ds$ ($L(\eta)^{2} \le E(\eta)$ by Cauchy--Schwarz, with equality for constant speed).
Expanding $E(\eta) - E(\gamma_{*})$ in $u$ and canceling linear variations via~\eqref{eq:geodesic-el} gives
\begin{align*}
  E(\eta) - E(\gamma_{*})
  &= \int_{0}^{1} \!\bigl(\|u'\|^{2} + a(\tilde{B})^{2} v'^{2} + R_{2}(u)(Z_{*}')^{2}\bigr)\,ds \\
  &\quad + 2\int_{0}^{1} \!\bigl(a(\tilde{B})^{2} - a(B_{*})^{2}\bigr) Z_{*}' v'\,ds,
\end{align*}
with $\tilde{B} = B_{*} + u$, $|R_{2}(u)| \le C_{2}\|u\|^{2}$, and $|a(\tilde{B})^{2} - a(B_{*})^{2}| \le 2M_{0}M_{1}\|u\|$.
Applying Young's inequality to absorb the cross term into $\frac{1}{2}\int_{0}^{1} a(\tilde{B})^{2} v'^{2}\,ds$ (cost $C_{3}(Z_{*}')^{2}\|u\|^{2}$), Poincar\'e $\int_{0}^{1}\|u\|^{2} \le \int_{0}^{1}\|u'\|^{2}$, and $|Z_{*}'| \le M_{0}^{2} r_{0}$, shrinking $r_{0}$ so $(C_{2} + C_{3})M_{0}^{4} r_{0}^{2} \le 1/2$ yields coercivity about $\gamma_{*}$:
\[
  E(\eta) - E(\gamma_{*}) \ge \tfrac{1}{2}\int_{0}^{1}\bigl(\|u'\|^{2} + v'^{2}\bigr)\,ds \ge 0.
\]
For any $C^{1}$ curve $\eta$, reparametrizing by normalized smoothed arclength $\tilde{\sigma}_{\delta}(s)/S_{\delta}$ where $\tilde{\sigma}_{\delta}(s) = \int_{0}^{s}\sqrt{\|\eta'\|_{g}^{2} + \delta^{2}}\,d\tau$ and $S_{\delta} = \tilde{\sigma}_{\delta}(1) \le L(\eta) + \delta$ gives speed at most $S_{\delta}$, so $L(\gamma_{*})^{2} \le S_{\delta}^{2}$ and $\delta \downarrow 0$ yields $L(\gamma_{*}) \le L(\eta)$.
If $\eta$ has constant speed and $L(\eta) = L(\gamma_{*})$, then $E(\eta) = E(\gamma_{*})$, forcing $u' \equiv 0$, $v' \equiv 0$, and $\eta = \gamma_{*}$.

\smallskip\noindent\textbf{Step 2 (Global injectivity radius and fiber specialization).}
Since $a \ge 1$, $g \ge dx^{2} + dy^{2} + dz^{2}$, so every $C^{1}$ curve $\eta$ obeys
\begin{equation}\label{eq:coord-lb}
  \max_{c \in \{x, y, z\}} \bigl|(\eta(1) - \eta(0))_{c}\bigr| \le L(\eta).
\end{equation}
Set $r := \min(r_{0}/2, \pi/2) > 0$.
If $d_{M}(p, q) < r$, some $C^{1}$ curve $\eta_{0}$ to a lift $q_{0} = T_{k_{0}}(q)$ has $L(\eta_{0}) < r$, so $\|q_{0} - p\|_{\infty} < r \le r_{0}/2$ by~\eqref{eq:coord-lb} and Step~1 gives a unique minimizer $\gamma_{*}$ to $q_{0}$ with $L(\gamma_{*}) < r$.
Every other lift $T_{k}(q)$ ($k \neq k_{0}$) has $\|T_{k}(q) - p\|_{\infty} \ge 2\pi - r > r > L(\gamma_{*})$, ruling out all other homotopy classes; thus every pair at distance $< r$ has a unique shortest constant-speed geodesic segment (\texttt{exists\_\allowbreak{}has\penalty5000{}Inj\penalty5000{}Radius}). Outside Lean, Bishop's theorem~\cite{bishop1977cutloci} then gives $r \le \operatorname{inj}(T^{3}, M)$: ordinary cut points (with at least two minimizing geodesics) are dense in each cut locus, so any cut point at distance $< r$ would yield a nearby ordinary cut point at distance $< r$, contradicting uniqueness.
Choose $N_{0} \ge 3$ with $4\pi/N_{0} < r$.
For $N \ge N_{0}$ ($h = 2\pi/N$), the vertical segment $(b, z + hs)$ has length $h\,a(b) \le 2h < r$, so $d_{M}((b, z), (b, z + h)) \le h\,a(b) < r$, yielding uniqueness and $L(\gamma) \le h\,a(b)$; since $h \le 2\pi/3 < \pi$, $|(z + h + 2\pi k_{3}) - z| \ge h$ gives $h \le L(\gamma)$ via~\eqref{eq:coord-lb}.
\end{proof}

\section{Uniform Asymptotic for the Pursuit Velocity}

For $N \ge N_{0}$ ($h = 2\pi/N$) and the unique minimizing segment $\gamma = (B, Z)$ from $(b, z)$ to $(b, z + h)$ of length $L \in [h, h\,a(b)]$, fiber-translation invariance ensures that
\begin{equation}\label{eq:vel-def}
  V(b) = \frac{B'(0)}{L} \in \mathbb{R}^{2}
\end{equation}
depends only on $b = (x, y)$ with $\|V(b)\| \le 1$.

\begin{theorem}[Uniform Geodesic Pursuit Velocity Asymptotic]\label{thm:velocity}
  For the metric $M$ of Theorem~\ref{thm:metric}, there exists $N_{0} \ge 3$ such that for every $N \ge N_{0}$ ($h = 2\pi/N$) and every $\delta > 0$, there exists $\varepsilon > 0$ with the following property: whenever $0 < x < \varepsilon$, $y, z \in \mathbb{R}$, and $\gamma$ is a minimizing constant-speed geodesic segment on $(T^{3}, M)$ from $(x, y, z)$ to $(x, y, z + h)$ with length $L = L(\gamma)$,
  \begin{align*}
    \Bigl|\frac{\gamma_{x}'(0)}{L} + \frac{h}{2}\,\partial_{x} a(x, y)\Bigr| &\le \delta e^{-1/x}, \\
    \Bigl|\frac{\gamma_{y}'(0)}{L} + \frac{h}{2}\,\partial_{y} a(x, y)\Bigr| &\le \delta e^{-1/x}.
  \end{align*}
\end{theorem}

\begin{proof}
Let $N_{0}$ come from Theorem~\ref{thm:unique-geodesic}, so $\gamma = (b + w_{*}, Z_{*})$ solves the fixed-point BVP ($\Delta b = 0$, $\Delta z = h$).
Set $E := e^{-1/x}$ ($0 < x < 1/4$).
On $0 < u < 1/2$, differentiating~\eqref{eq:warp-def} gives
\begin{equation}\label{eq:grad-explicit}
  \partial_{x} a = \frac{e^{-1/u}}{u^{2}}\,H\!\Bigl(y - \frac{1}{u}\Bigr),
  \;\;
  \partial_{y} a = \tfrac{4}{5}\,e^{-1/u}\cos\!\Bigl(y - \frac{1}{u}\Bigr),
\end{equation}
where $H(u) := 1 + \frac{4}{5}(\sin u + \cos u)$, so $\|\nabla a(u, y)\| \le C_{1} e^{-1/u}/u^{2}$ and $\|\nabla^{2} a(u, y)\| \le C_{2} e^{-1/u}/u^{4}$ uniformly in $y$.

\smallskip\noindent\textbf{Step 1 (Base displacement $R = O(E/x^{2}) = o(x)$).}
Since $\Phi$ is a $1/2$-contraction, $R := \|w_{*}\|_{\infty} \le 2\|\Phi(0)\|_{\infty}$.
At $w = 0$, $J(0) = h\,a(b)^{2}$ and $F(0) \equiv h^{2} a(b)\nabla a(b)$, so~\eqref{eq:green-bounds} and $a \le 2$ yield $R \le \frac{1}{4}\|F(0)\|_{\infty} \le \frac{1}{2} h^{2} C_{1} E/x^{2}$.
Choosing $\varepsilon_{1} \in (0, 1/4)$ so $R \le x/2$ for $0 < x < \varepsilon_{1}$ keeps $B_{x}(s) \in [x/2, 3x/2] \subset (0, 1/2)$, where $a(B(s)) - 1 = O(e^{-2/(3x)}) = o(x^{4})$ and $\operatorname{Lip}_{\overline{B}(b, R)}(\nabla a) \le C_{3} e^{-2/(3x)} x^{-4} = O(x^{4})$.

\smallskip\noindent\textbf{Step 2 (Expansions of $J$, $L$, and $B''$).}
By~\eqref{eq:ang-mom}, $J(w_{*}) = h(1 + O(x^{4}))$, while $h \le L \le h\,a(b) = h(1 + O(E))$ gives $L^{-1} = h^{-1}(1 + O(E))$.
Along $\gamma$, $\|\nabla a(B(s)) - \nabla a(b)\| \le \operatorname{Lip}_{\overline{B}(b, R)}(\nabla a)\,R = O(x^{2} E)$, so $B''(s) = J(w_{*})^{2}\nabla a(B(s))/a(B(s))^{3}$ satisfies $\sup_{s \in [0, 1]} \|B''(s) - h^{2}\nabla a(b)\| = O(x^{2} E) = o(E)$ uniformly in $y$.

\smallskip\noindent\textbf{Step 3 (Integration by parts for $V(b)$).}
By~\eqref{eq:green-bounds}, $B'(0) = -\int_{0}^{1} (1 - s)\,B''(s)\,ds = -\frac{1}{2}h^{2}\nabla a(b) + O(x^{2} E)$.
Dividing by $L = h(1 + O(E))$ with $\|\nabla a(b)\| = O(E/x^{2})$ gives $V(b) = B'(0)/L = -\frac{h}{2}\nabla a(b) + O(x^{2} E) + O(E^{2}/x^{2}) = -\frac{h}{2}\nabla a(b) + o(E)$ uniformly in $y$, yielding both component bounds for $0 < x < \varepsilon \le \varepsilon_{1}$.
\end{proof}

\smallskip\noindent\textbf{Exact first-variation gradient-flow identity (outside Lean).}
For fixed $N \ge N_{0}$ ($h = 2\pi/N$), set $\ell(b) := d_{M}((b, 0), (b, h))$.
Fiber reflection $(x, y, z) \mapsto (x, y, h - z)$ is an isometry of~\eqref{eq:warped-metric} swapping $(b, 0)$ and $(b, h)$, so uniqueness forces $B(1 - s) = B(s)$ and $B'(1) = -B'(0)$.
First variation of arclength with respect to $b$ gives $\nabla\ell(b) = (B'(1) - B'(0))/L(\gamma) = -2\,V(b)$, so $\dot{b} = V(b) = -\frac{1}{2}\nabla\ell(b)$ is an exact negative gradient flow of $\frac{1}{2}\ell(b)$ (integrating the uniform $x$-derivative error from $\ell(0, y) = h$ yields $\ell(b) = h\,a(b) + o(x e^{-1/x})$), explaining why flat spiral potentials such as White~\cite{white1992nonunique} carry over to symmetric cyclic pursuit.
None of the five proofs uses this identity.

\section{Invariant Phase Strip and Infinite Winding}

Fix $N \ge N_{0}$ from Theorems~\ref{thm:unique-geodesic} and~\ref{thm:velocity} ($h = 2\pi/N$, $2h < r$) and consider symmetric configurations
\begin{equation}\label{eq:sym-config}
  b_{i}(t) = \bigl(x(t),\, y(t),\, z(t) + i h\bigr),
  \qquad i \in \{0, 1, \dots, N - 1\}.
\end{equation}
Fiber-translation invariance makes $\gamma_{i}^{t}$ the $i h$-shift of $\gamma_{0}^{t}$, giving a common unit tangent $(V_{x}, V_{y}, V_{z})(x, y)$.
By Step~1 of Theorem~\ref{thm:unique-geodesic}, $b \mapsto w_{*}(b)$ and hence $b \mapsto V(b)$ are globally Lipschitz with Euclidean norm $\le 1$, so Picard--Lindel\"of yields a unique global $C^{1}$ solution from any $(x_{0}, y_{0}, z_{0})$, with $d_{M}(b_{i}(t), b_{i+1}(t)) = L(\gamma_{i}^{t}) \in [h, h\,a(b(t))] \subset (0, r)$ (collision-free, solving~\eqref{eq:pursuit-ode} on $[0, \infty)$).
Lifting $y(t)$ continuously to $\mathbb{R}$, set
\begin{equation}\label{eq:phase-def}
  \psi(t) = y(t) - \frac{1}{x(t)} \quad (x(t) > 0),
\end{equation}
\begin{equation}\label{eq:strip-def}
  [A, B] := \Bigl[\frac{5\pi}{4},\, \frac{17\pi}{12}\Bigr].
\end{equation}

\begin{theorem}[Global Infinite Winding]\label{thm:winding}
  For the metric $M$ of Theorem~\ref{thm:metric}, there exist $N \ge 3$ and trajectories $x, y, z : \mathbb{R} \to \mathbb{R}$ together with minimizing segments $\gamma_{i}^{t}$ ($i \in \{0, \dots, N-1\}$) such that the symmetric configuration~\eqref{eq:sym-config} is a global non-colliding cyclic geodesic pursuit solution on $(T^{3}, M)$ with consecutive distances below a radius $r > 0$ under which shortest geodesic segments are unique, satisfying $L(\gamma_{i}^{t}) \ge 2\pi/N$ and $x(t) > 0$ for all $t \ge 0$, $\lim_{t \to \infty} y(t) = +\infty$, and $\lim_{t \to \infty} x(t) = 0^{+}$.
\end{theorem}

\begin{proof}
\noindent\textbf{Step 1 (Exact trigonometric margins on $[A, B]$).}
Since $\pi < A < B < 3\pi/2$, $\cos u$ increases on $[A, B]$ to its maximum at $B = \pi + 5\pi/12$, giving $\cos u \le -(\sqrt{6} - \sqrt{2})/4 \approx \val{cos_at_b_dec}$; from $(\sqrt{6} - \sqrt{2})^{2} = 8 - 4\sqrt{3}$ and $7^{2} = 49 > 48 = 16 \cdot 3$, $\sqrt{6} - \sqrt{2} > 1$, hence $\cos u < -1/4$ on $[A, B]$.
At $A = 5\pi/4$, $H(A) = 1 - 4\sqrt{2}/5 \approx \val{h_at_a_dec} \le -1/10 < 0$ (since $32 \cdot 100 = 3200 > 3025 = 25 \cdot 11^{2}$, $32 > 25$).
At $B = 17\pi/12$, $\sin B + \cos B = -\sqrt{6}/2$ gives $H(B) = 1 - 2\sqrt{6}/5 \approx \val{h_at_b_dec} \ge 1/100 > 0$ (since $99^{2} = 9801 > 9600 = 6 \cdot 40^{2}$, $24 < 25$).

\smallskip\noindent\textbf{Step 2 (Positive invariance and divergence).}
By Theorem~\ref{thm:velocity} and~\eqref{eq:grad-explicit}, on $0 < x < \varepsilon(\delta)$ ($E = e^{-1/x}$, $|r_{x}|, |r_{y}| \le \delta E$), $\dot{y} = -\frac{2h}{5}E\cos\psi + r_{y}$ and $\dot{x} = -\frac{h}{2}(E/x^{2})H(\psi) + r_{x}$.
Differentiating $\psi = y - 1/x$ gives
\begin{equation}\label{eq:psi-dot}
  \frac{x^{4}\dot{\psi}}{E}
  = -\frac{h}{2}\,H(\psi) + x^{4}\frac{\dot{y}}{E} + x^{2}\frac{r_{x}(x, y)}{E}.
\end{equation}
Pick $\delta \in (0, h/20]$ and $\varepsilon \in (0, \min(1/2, \varepsilon(\delta)))$ small enough that for $0 < x < \varepsilon$: (i) $\dot{y} \ge \frac{2h}{5}\cdot\frac{1}{4}E - \frac{h}{20}E = \frac{h}{20}E > 0$ on $[A, B]$; (ii) at $\psi = A$, $x^{4}\dot{\psi}/E \ge \frac{h}{20} - x^{4} - x^{2}\delta > 0$; and (iii) at $\psi = B$, $x^{4}\dot{\psi}/E \le -\frac{h}{200} + x^{4} + x^{2}\delta < 0$.

Take $\psi_{0} = (A + B)/2 = 4\pi/3 \in (A, B)$ and $x_{0} \in (0, \varepsilon)$ satisfying
\begin{equation}\label{eq:init-margin}
  y_{0} - B := \frac{1}{x_{0}} + \psi_{0} - B > \frac{1}{\varepsilon},
\end{equation}
and start at $(x_{0}, y_{0}, 0)$.
If the trajectory ever leaves $\{0 < x < \varepsilon,\, A \le \psi \le B\}$, let $T > 0$ be the infimal exit time; on $[0, T)$, $0 < x < \varepsilon$, $A \le \psi \le B$, and $\dot{y} > 0$.
All four exits are impossible:
(1)~$|\dot{y}| \le 1$ gives $y(t) \le y_{0} + T$ and $1/x(t) = y - \psi \le y_{0} + T - A$, so $x(T) \ge (y_{0} + T - A)^{-1} > 0$;
(2)~$\dot{y} > 0$ gives $y(T) \ge y_{0}$ and $1/x(T) \ge y_{0} - B > 1/\varepsilon$ by~\eqref{eq:init-margin}, so $x(T) < \varepsilon$;
(3)~$\psi(T) = A$ implies $\dot{\psi}(T) > 0$, contradicting $\psi \ge A$ on $[0, T)$;
(4)~$\psi(T) = B$ implies $\dot{\psi}(T) < 0$, contradicting $\psi \le B$ on $[0, T)$.
Continuity extends trapping past $T$, contradicting minimality.
Thus $y(t)$ is strictly increasing on $[0, \infty)$.
If $y(t) \le Y < \infty$, then $1/x(t) \le Y - A$ gives $\dot{y}(t) \ge \frac{h}{20}e^{-(Y - A)} > 0$, contradicting $y \le Y$.
Hence $y(t) \to +\infty$, $0 < x(t) = (y(t) - \psi(t))^{-1} \le (y(t) - B)^{-1} \to 0^{+}$, and $L(\gamma_{i}^{t}) \ge 2\pi/N$ by Theorem~\ref{thm:unique-geodesic}.
\end{proof}

\section{Proof of Theorem~\ref{thm:main}}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Take $M$ from Theorem~\ref{thm:metric} and $(N, x, y, z, \gamma_{i})$ from Theorem~\ref{thm:winding} ($h = 2\pi/N$, $N \ge 3$).
Property~(1) is given directly by Theorem~\ref{thm:winding}.
For~(2), fiber-translation invariance makes $\gamma_{i}^{t}$ the $ih$-shift of $\gamma_{0}^{t}$, so $L(\gamma_{i}^{t}) = L(\gamma_{0}^{t}) \ge 2\pi/N > 0$; the uniform-slot concatenation $\beta^{t}(s) = \gamma_{j}^{t}(Ns - j)$ on $[j/N, (j+1)/N]$ has constant arclength speed $N L(\gamma_{0}^{t})$ on each piece (piecewise smooth off corners) and total length $N L(\gamma_{0}^{t}) \ge 2\pi$.

For~(3), fix $y^{*} \in \mathbb{R}$.
Since $y(t) \to +\infty$, the intermediate value theorem gives $s_{m} \to +\infty$ with $y(s_{m}) = y^{*} + 2\pi m$ for all sufficiently large integers $m$ (specifically $m > (y(0) - y^{*})/(2\pi)$); compactness of $[0, 2\pi]$ yields a subsequence $t_{k} = s_{m_{k}} \to +\infty$ with $z(t_{k}) \equiv z_{k} \to z^{*} \pmod{2\pi}$.
By Theorem~\ref{thm:metric}(3), $\alpha_{y^{*}, z^{*}}(s) = (0, y^{*}, z^{*} + 2\pi s)$ is a closed geodesic.
Along $\gamma_{j}^{t_{k}}$, Step~1 of Theorem~\ref{thm:velocity} keeps $B_{j}^{t_{k}}(u)$ within $R(t_{k}) = O(e^{-1/x(t_{k})}/x(t_{k})^{2}) \to 0$ of $(x(t_{k}), y(t_{k}))$, while $a \to 1$ uniformly gives $\sup_{u \in [0, 1]} |Z_{j}^{t_{k}}(u) - (z(t_{k}) + jh + hu)| \to 0$.
Since $d_{M}(p, q) \le 2\|p - q\|_{\mathrm{eucl}}$, $\sup_{s \in [0, 1]} d_{M}(\beta^{t_{k}}(s), \alpha_{y^{*}, z^{*}}(s)) \to 0$.

For~(4), let $d_{S^{1}}(u, v) := |\operatorname{wrap}_{\pi}(u - v)| \in [0, \pi]$.
Because $g \ge dy^{2}$, every $C^{1}$ curve from $p$ to $T_{k}(q)$ has length at least $|q_{y} + 2\pi k_{2} - p_{y}| \ge d_{S^{1}}(p_{y}, q_{y})$, giving
\begin{equation}\label{eq:y-lip}
  d_{S^{1}}(p_{y}, q_{y}) \le d_{M}(p, q)
  \qquad \text{for all } p, q \in \mathbb{R}^{3}.
\end{equation}
If some lifted loop $\alpha : \mathbb{R} \to \mathbb{R}^{3}$ ($\alpha(s + 1) = T_{k}(\alpha(s))$) satisfied~\eqref{eq:conv-mod-rot}, then for $\varepsilon = \pi/4$ there would exist $T$ such that every $t \ge T$ has $c_{t} \in \mathbb{R}$ with $\sup_{s \in [0, 1]} d_{M}(\beta^{t}(s), \alpha(s + c_{t})) < \pi/4$.
Applying~(3) at $y^{*} = 0$ gives $t^{(0)} \ge T$ and $z^{(0)}$ with $\sup_{s} d_{M}(\beta^{t^{(0)}}(s), \alpha_{0, z^{(0)}}(s)) < \pi/4$; triangle inequality and~\eqref{eq:y-lip} yield $d_{S^{1}}(0, \alpha_{y}(s + c_{t^{(0)}})) < \pi/2$ for all $s \in [0, 1]$, hence $d_{S^{1}}(0, \alpha_{y}(u)) < \pi/2$ for all $u \in \mathbb{R}$ by $1$-periodicity.
The same argument at $y^{*} = \pi$ gives $d_{S^{1}}(\pi, \alpha_{y}(u)) < \pi/2$, yielding $\pi = d_{S^{1}}(0, \pi) \le d_{S^{1}}(0, \alpha_{y}(0)) + d_{S^{1}}(\alpha_{y}(0), \pi) < \pi$, a contradiction.
\end{proof}

\begin{remark}[Scope of Subsequential Limits]\label{rem:subseq-scope}
  Theorem~\ref{thm:main}(3) gives an existential phase $z^{*}$ per $y^{*}$; by compactness of $T^{2}$ and $x(t) \to 0^{+}$, every subsequential limit of $\beta^{t}$ modulo rotations is such a fiber closed geodesic (an elementary converse outside the five Lean-compared declarations).
\end{remark}

\begin{figure}[t]
  \centering
  \includegraphics[width=0.78\linewidth]{figures/fig_geodesic_pursuit.png}
  \caption{Numerical reduced trajectory over three revolutions ($N = 16$, backward Euler in $y$ with discretized BVP solver; $z$ not integrated; $x_{0} = \val{orbit_x_start}$, $\psi_{0} = 4\pi/3$). (A) Post-capture decay from $x_{\mathrm{cap}} = \val{orbit_x_captured}$ to $x = \val{orbit_x_end}$ ($\Delta y = \val{orbit_delta_y}$ rad), tracking $(1/x_{\mathrm{cap}} + \Delta y)^{-1}$ with computed loop length above $2\pi - 10^{-12}$ (min $\val{orbit_min_len}$); inset shows capture onto $\psi^{*} \approx \val{psi_star_dec} \in (A, B)$. (B) Projection $y(t) \bmod 2\pi$ crossing $y^{*} = 0, \pi$ (separation $\ge \pi$).}
  \label{fig:orbit}
\end{figure}

\section{Numerical Illustrations}

Theorems~\ref{thm:main}--\ref{thm:winding} are proved analytically and checked in Lean~4 without numerical approximation (the step $r \le \operatorname{inj}(T^{3}, M)$, the non-analyticity of the metric, the first-variation note in Section~4, and the converse in Remark~\ref{rem:subseq-scope} remain outside Lean); \texttt{compute.py} adds two illustrative diagnostics (neither part of any proof, and the proofs give no explicit $N_{0}$ or $\varepsilon$ certifying $N \in \{16, 40, 100\}$).

First, discretizing~\eqref{eq:green-op}--\eqref{eq:bvp-op} with $256$ midpoint cells, $6$ Picard iterations, and cancellation-free $\delta = a - 1$ ($a^{-2} = 1 - (2\delta + \delta^{2})/(1 + \delta)^{2}$) across $N \in \{16, 40, 100\}$, $x \in \{0.04, 0.03, 0.02\}$, and $19$ phases in $[5\pi/4, 17\pi/12]$ ($\val{bvp_sample_count}$ samples) gives $V_{y} > 0$, strictly inward endpoint drift ($\dot{\psi}|_{A} > 0$, $\dot{\psi}|_{B} < 0$), and $h \le L \le h\,a(b)$ within $10^{-15}$.
The $256$-midpoint excursion (rounded up; a proxy for $R$, not a continuum bound) is at most $\val{disp_n16_x04_sci}$ at $(16, 0.04)$ and $\val{disp_n16_x02_sci}$ at $(16, 0.02)$.
In Table~\ref{tab:bvp-errors}, $\max_{\psi}\|V + (h/2)\nabla a\| / ((h/2)e^{-1/x})$ drops from $\val{err_n16_x04}$ at $(16, 0.04)$ to $\val{err_n16_x02}$ at $(16, 0.02)$ (overall max $\val{max_scaled_err_sci}$), with $(256, 6)$ vs.\ $(512, 10)$ refinement agreement $\val{refine_diff_sci}$ at $(16, 0.04, A)$.
At $x = 0.02$ the two terms of $V + (h/2)\nabla a$ cancel below double-precision resolution, so \texttt{compute.py} evaluates that column at the same samples in $30$-digit decimal arithmetic (a $40$-digit run of its $N = 16$ row and the double-precision $(16, 0.03)$ row agree with it).
Mutated-input controls confirm sign reversal fails by $> 10^{2}$ and phases outside $[A, B]$ ($3\pi/2$, $\pi$) lose the sign margins.

\begin{table}[t]\papertablefit{1}
\centering
\caption{Maximum scaled velocity residual over $19$ phases in $[A, B]$ ($\val{bvp_sample_count}$ samples total; column $x = 0.02$ in $30$-digit decimal arithmetic).}
\label{tab:bvp-errors}
\small
\begin{tabular}{@{}rrrr@{}}
\toprule
$N$ & $x = 0.04$ & $x = 0.03$ & $x = 0.02$ \\
\midrule
$16$  & $\val{err_n16_x04}$  & $\val{err_n16_x03}$  & $\val{err_n16_x02}$ \\
$40$  & $\val{err_n40_x04}$  & $\val{err_n40_x03}$  & $\val{err_n40_x02}$ \\
$100$ & $\val{err_n100_x04}$ & $\val{err_n100_x03}$ & $\val{err_n100_x02}$ \\
\bottomrule
\end{tabular}
\end{table}

Second, since $\dot{y} > 0$ on $[A, B]$ and $1/x + \psi = y$, we integrate the reduced scalar ODE for $\psi(y)$ at $N = 16$ from $x_{0} = \val{orbit_x_start}$, $\psi_{0} = 4\pi/3$ by backward Euler in $y$ using the BVP velocity ($z$ not integrated), verifying bracket sign changes at both ends and $V_{y} > 0$ at every step.
The run captures $\psi^{*} \approx \val{psi_star_dec}$ ($x_{\mathrm{cap}} = \val{orbit_x_captured}$) and completes $3$ revolutions ($\Delta y = \val{orbit_delta_y}$ rad); step/grid refinement shifts final $\psi$ and relative $x$ by at most bisection resolution $\val{orbit_bisect_res_sci}$.
Across the $3$ revolutions, $x$ decays monotonically to $\val{orbit_x_end}$, $\psi \in [\val{orbit_psi_min}, \val{orbit_psi_max}] \subset (A, B)$, and computed loop length stays above $2\pi - 10^{-12}$, rounded minimum $\val{orbit_min_len}$ (Figure~\ref{fig:orbit}; $2\pi$ is proved analytically).

\section{Lean~4 Formalization and Verification Scope}

\texttt{Gekhtman\penalty5000{}Pursuit} proves in pure-kernel Lean~4 with Mathlib Theorems~\ref{thm:main}--\ref{thm:winding}, matching the five compared declarations in \texttt{Challenge.lean} and \texttt{comparator.json}; its supporting lemma \texttt{pursuit\allowbreak{}Loop\_\allowbreak{}piecewise\_\allowbreak{}constant\_\allowbreak{}speed} proves the piecewise constant speed of $\beta^{t}$.
Of the six claims graded in the statement audit, the five compared theorems (the 5/5 of Section~10) are exact in Lean; the sixth, $r \le \operatorname{inj}(T^{3}, M)$, is not formalized and rests on Bishop's theorem~\cite{bishop1977cutloci}.
\texttt{Verify.lean} checks 122 declarations under \texttt{propext}, \texttt{Classical.\allowbreak{}choice}, and \texttt{Quot.sound} alone (zero \texttt{sorry} outside \texttt{Challenge.lean}, zero \texttt{native\_\allowbreak{}decide}); \mbox{\texttt{Sanity.lean}} adds 44 kernel-checked witnesses and checks across all 22 definitions in \texttt{Defs.lean}.

\section{Scope, Limitations, and Prior Work}

\textbf{Smooth vs.\ real-analytic and curvature-restricted manifolds.}
Because $e^{-1/x}$ is infinitely flat at $x = 0$, the metric is $C^{\infty}$ and non-analytic, leaving the real-analytic case unresolved (no resolution found in the searches logged).
Gekhtman's nonpositive-curvature convergence theorem~\cite{gekhtman2016arxiv,gekhtman2017pjm} (\S8, Theorem~8.6) is unaffected, and constant positive curvature lies outside this construction.

\textbf{Geometric precedent.}
The flat spiral potential follows White~\cite{white1992nonunique} (Theorem~2), whose metric $dx^{2} + dy^{2} + (2 - V)\,ds_{S^{2}}^{2}$ with $V = -\exp(-1/y^{2})\sin(x + 1/y)$ yields a damped second-order ODE (eq.~(3) in~\cite{white1992nonunique}) with a continuum of tangent maps; here symmetric cyclic pursuit obeys an exact first-order negative gradient reduction with base velocity asymptotic to $-(h/2)\nabla a$ as $x \downarrow 0$ for fixed sufficiently large $N$ (Theorem~\ref{thm:velocity}).

\textbf{Prior-work screening \& AI disclosure.}
No prior resolution of Conjecture~4.1 was found in the searches logged (arXiv, \textit{Pacific J.\ Math.}, CrossRef, Semantic Scholar, OpenAlex, COCI, zbMATH, Zenodo, Hexagon, MathOverflow/Math.\ SE, CORE, OEIS, Scholar, and GitHub; excludes paywalled, unpublished, and robots-excluded sources; some secondary queries rate-limited).
The Lean~4 package, \texttt{compute.py}, and the figure script accompany this preprint in the companion repository.
Generated and checked by AI systems; no human mathematician has yet refereed the proof.

\FloatBarrier

\section{Formal Verification, Reproducibility, and AI Disclosure}\label{sec:verif}\label{sec:trust-boundary}

\begin{sloppypar}
The Lean proofs listed below were checked in Lean~4 (\texttt{leanprover/\allowbreak{}lean4:v4.\allowbreak{}35.0}) in library \texttt{Gekhtman\penalty5000{}Pursuit} ($122$ audited declarations in the sealed snapshot, plus $17$ generated lemmas) using only standard axioms (\texttt{propext}, \texttt{Classical.\allowbreak{}choice}, \texttt{Quot.sound}), with zero \texttt{sorry} and zero \texttt{native\_\allowbreak{}decide}. Table~\ref{tab:verif} maps every tracked statement to its proof status and Lean~4 declaration.

\begin{itemize}[leftmargin=1.8em,itemsep=2pt,topsep=4pt]
\raggedright
\item \textbf{Main results:} $1$ of $1$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Abstract claims:} $5$ of $5$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{All tracked proved claims:} $5$ of $5$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Verification status:} Independent kernel replay: sealed. Statement audit: 5/5 exact (automated check only). Witness module (Sanity.lean via GekhtmanPursuit/receipt.json): 3 of 3 binder-inhabitation checks checked by the kernel build.
\item \textbf{Public Repository:} The paper's public repository holds the Lean~4 definitions and theorem signatures (selected for this paper: $22$ definitions, $5$ theorem signatures), $3$ of $3$ binder-inhabitation checks checked by the kernel build, the recorded axiom output (\texttt{axioms.out}), the statement audit (\texttt{fidelity.json}), and the check receipt with per-file SHA-256 checksums (\texttt{receipt.json}).
\item \textbf{Companion result page:} \url{https://mathdiscoveries.org/results/arxiv-1602-03259-gekhtman-pursuit-conj-4-1}
\end{itemize}
\end{sloppypar}

\begin{table}[htbp]\papertablefit{2}
\centering
\caption{Claim-to-Lean~4 verification map for tracked statements in this paper.}
\label{tab:verif}\label{tab:trust-ledger}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.37\linewidth}>{\raggedright\arraybackslash}p{0.11\linewidth}>{\raggedright\arraybackslash}p{0.46\linewidth}}
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
Theorem~\ref{thm:main}: Refutation of Gekhtman's Conjecture~4.1 & Lean Kernel & \texttt{Gekhtman\allowbreak{}Pursuit.\allowbreak{}refutation\_\allowbreak{}gekhtman\_\allowbreak{}conjecture\_\allowbreak{}4\_\allowbreak{}1} \\
Theorem~\ref{thm:metric}: Smooth Warped-Product Metric & Lean Kernel & \texttt{Gekhtman\allowbreak{}Pursuit.\allowbreak{}gekhtman\_\allowbreak{}metric\_\allowbreak{}smooth\_\allowbreak{}and\_\allowbreak{}ge\_\allowbreak{}one} \\
Theorem~\ref{thm:unique-geodesic}: Unique Shortest Fiber Geodesic & Lean Kernel & \texttt{Gekhtman\allowbreak{}Pursuit.\allowbreak{}unique\_\allowbreak{}shortest\_\allowbreak{}fiber\_\allowbreak{}geodesic} \\
Theorem~\ref{thm:velocity}: Uniform Geodesic Pursuit Velocity Asymptotic & Lean Kernel & \texttt{Gekhtman\allowbreak{}Pursuit.\allowbreak{}pursuit\_\allowbreak{}velocity\_\allowbreak{}asymptotic} \\
Theorem~\ref{thm:winding}: Global Infinite Winding & Lean Kernel & \texttt{Gekhtman\allowbreak{}Pursuit.\allowbreak{}cyclic\_\allowbreak{}pursuit\_\allowbreak{}infinite\_\allowbreak{}winding} \\
\bottomrule
\end{tabular}
\end{table}
\FloatBarrier

AI systems generated and checked this work, including the proof architecture, formalization, computational checks, and drafting of this manuscript. No human mathematician has yet refereed the proof.

\end{document}